\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,tikz}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Approximation of four-variable Boolean costs at treewidth two: Exact regimes and sharp constructions},pdfauthor={Robert Barritz},pdfsubject={Preprint, edition 3, 25 October 2026; proof-supported candidate results},pdfkeywords={Boolean cost functions, treewidth, uniform approximation, auxiliary variables}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\B}{\{0,1\}}
\newcommand{\Eset}{\mathcal E}\newcommand{\Oset}{\mathcal O}\newcommand{\xor}{\mathbin\oplus}
\newcommand{\eps}{\varepsilon}\newcommand{\dist}{\operatorname{dist}}
\title{Approximation of four-variable Boolean costs at treewidth two\\[3pt]\large Exact regimes and sharp constructions}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{Preprint, edition 3, 25 October 2026\\[4pt]\small DOI: \href{https://doi.org/10.5281/zenodo.23642721}{10.5281/zenodo.23642721}}
\begin{document}\maketitle
\begin{abstract}
A finite network of Boolean variables with nonnegative unary and pair costs
defines a boundary function by minimizing over its hidden variables. We study
uniform approximation of rational tables on four boundary variables by
networks of ordinary treewidth at most two with at most eighteen nonseparable
pair interactions, retaining absolute costs. A target parity gap $\Delta$
survives every approximation of error less than $\Delta/2$. Under stated
structural and ternary synthesis premises, this gives a finite exact procedure
which returns the optimum below that threshold, a rational attaining network
and a matching lower certificate, or excludes every error below the threshold.
When this guarantee is lost, other constructions become possible. An elementary
comparison of four assignments with two assignments gives lower bounds at
every width and resource budget. We construct a full-dimensional region on
which one hidden variable and at most seven pair interactions attain a matching
bound, with a closed capacity criterion. Under the ternary synthesis and
strict-face resource premises, a different two-parameter family has an exact
approximation error, with ten pair interactions and three hidden variables
jointly necessary and sufficient at that error. A separation, conditional on
the ternary synthesis premise, shows that the assignment inequalities do not
characterize width-two approximation. A finite linear-programming argument also proves
rational attainment for arbitrary rational targets. Practical general
optimization remains open. Targets are supplied as tables, without assuming
that they have an exact network realization.
\end{abstract}

\paragraph{Status and human assessment.}
The results are proof-supported candidates under AIM-R v2.6
\cite{aimr}, with the imported candidate theorems in
Section~\ref{sec:model} retained as explicit hypotheses. Written proofs,
exact checks and scoped AI reviews are supplied. No human mathematician has
examined this work. No proof-assistant formalization is claimed. The assurance
record distinguishes these facts from publication and mathematical status.

\section{Introduction}\label{sec:intro}

Eliminating hidden variables can turn a sum of simple local costs into a
complicated function of the observed variables. Conversely, an observed cost
table can be fitted by choosing a network and its local costs. The fitting
problem changes when the allowed graph must have small treewidth or use only
a few pair interactions. We investigate this problem for four observed
Boolean variables, treewidth two, and eighteen pair interactions.

Such fitting is a constrained form of approximate quadratization: a cost on
several variables is replaced by pair costs and auxiliary variables.
Uniform error controls the objective at every assignment, while a pair budget
and a treewidth bound restrict the size and inference structure of the
replacement. Classical quadratizations study auxiliary counts without these
nonnegative-cell and width restrictions \cite{abcg,abcg-symmetric}.
The present model isolates their interaction with approximation error; no
application-specific performance guarantee is claimed.

The number eighteen comes from an exact structural threshold: a width-two
response with a strict parity gap requires eighteen interactions and has a
prescribed form at equality. An error of less than half the target's gap
preserves that strictness. Consequently all sufficiently accurate competitors
have one of three simple graph shapes. Their remaining parameters can be
optimized exactly. At larger errors the strictness argument stops applying;
one must allow different graphs and use other obstructions.

The resulting distinction is the organizing idea of this paper. Below the
half-gap threshold, graph structure supplies complete coverage. Beyond it,
we give exactly solved regions and families, rather than a complete optimizer.
The lower bounds there come from two different sources. Some are valid for
every nonnegative pair-cost network, regardless of graph. Others detect
treewidth two through a three-variable slice. Separating those mechanisms
explains both a small explicit constructor and a limitation of the universal
inequalities.

\subsection{Results and proof roadmap}

Write $d_{18}(F)$ for the best uniform error in the model defined in
Section~\ref{sec:model}. The principal results are as follows.
\begin{enumerate}
\item If $F$ has strict parity gap $\Delta$, an exact finite procedure either
finds $d_{18}(F)<\Delta/2$, with a rational network and a matching lower
certificate, or certifies $d_{18}(F)\ge\Delta/2$. It uses the imported
minimum-scope graph and ternary synthesis results, not a graph census.
\item A four-input, two-output cell comparison gives universal lower bounds.
For four observed bits its nontrivial inequalities have 336 different
coefficient vectors in five cube-symmetry classes. The catalogue belongs to
this one operation, not to all valid network inequalities.
\item A one-hidden construction with at most seven pair interactions attains
the corner lower bound on a full-dimensional region. Its only feasibility
subproblem has three nonnegative variables and admits a closed interval test.
No imported classification is needed for this region.
\item For $T>0$ and $T/3\le H<T$, an explicit family has optimal error
$(3T-H)/8$. At that radius ten pair interactions and three hidden variables
are both necessary and attained. Error optimality uses ternary synthesis;
the resource obstruction uses a separate strict-face theorem and also permits
signed real primitive cells.
\item A particular table has distance $5/2$ to the universal inequality cone,
but distance at least $21/8$ to width-two networks, the latter bound under
Import~\ref{imp:ternary}. This does not determine
that table's network optimum.
\end{enumerate}

Section~\ref{sec:model} states the model and exact imported interfaces.
Section~\ref{st:section} explains the strict-regime reduction before describing
the finite linear programs and their certificates. Section~\ref{sec:exchange}
develops the cell comparison and shows that the half-gap boundary is attained
by elementary examples. The next two sections give the seven-pair construction
and the contrasting slice obstruction. Appendix~\ref{app:attainment} supplies
the finite rational-attainment argument used to delimit the general problem.

\subsection{Relation to earlier work}

Boundary minimization is the expressibility operation of valued constraint
theory. Preservation of inequalities under this operation is a standard
method, developed through multimorphisms and weighted polymorphisms
\cite{ccjk,ccj,zcj,cccjz}. In particular, the Boolean majority mechanism has
an explicit antecedent in \cite[Proposition~4.9]{ccj}. Finite inequality
descriptions for four-variable expressibility also precede this work
\cite[Theorem~16]{zcj}. We use that methodology rather than claim it as new.
The present four-to-two comparison depends on a nonnegative absolute baseline;
ordinary balanced multimorphisms have a different offset convention. Modern
approximation-polymorphism frameworks also allow slope comparisons
\cite{pluri,bcr}. Thus unequal input/output counts alone are not a novelty
claim. Our contribution concerns the particular constrained distances,
constructions and proof interfaces stated here.

For a fixed two-block split, the expression
$\min_q(A(a,b,q)+B(q,c,d))$ is familiar min-plus rank-two factorization
geometry \cite{dss,hook}. Here both factors must additionally satisfy an
explicit nonnegative ternary synthesis criterion. One-hidden, two-branch
geometry is familiar from tropical restricted Boltzmann models
\cite{cms}, and auxiliary-variable counts are studied in quadratization
\cite{abcg,abcg-symmetric}. In particular, the parity construction in
\cite[Theorem~4.6]{abcg-symmetric} uses $\lfloor n/2\rfloor$ auxiliaries
in a signed polynomial formulation without a treewidth restriction.
Those settings do not supply the present absolute-cost,
treewidth and genuine-pair restrictions. Related cone-decomposition work
\cite{ssm} addresses a different decomposition and optimization problem.

Within the author's companion papers, the present paper uses the exact
compression and rigidity results \cite{compression} and the equality graphs
for parity responses \cite{parity}. The exact nonflat recognition results
\cite{nonflat} concern attaining zero error, including an unknown Sun-tree
shape; here the target need not be exactly realizable. The ternary
approximation and capacity paper \cite{acap} has a different boundary size
and approximation class. Neither that work nor the present fitting errors
should be described as the same resource penalty. The bounded attribution
audit in the support gives precise comparisons, recent adjacent work and
its limits; worldwide priority is not asserted.

\tableofcontents
\section{Model and imported results}\label{sec:model}

\subsection{Absolute costs, genuine pairs and width}

Let $V=X\sqcup Z$, where $X=\{0,1,2,3\}$ is observed and $Z$ is a finite
set of hidden vertices. All variables take values in $\B$. A presentation
has energy
\begin{equation}\label{eq:energy}
 \Phi(x,z)=c+\sum_{v\in V}U_v(x_v)
                 +\sum_{\{u,v\}\subseteq V}Q_{uv}(x_u,x_v),
 \qquad G(x)=\min_{z\in\B^Z}\Phi(x,z).
\end{equation}
Initially $c$ and all primitive cells are nonnegative rational numbers.
An explicitly identified extension permits finite nonnegative real cells.
The sums are finite. Unary tables and the constant are retained in the
response; they are not charged as pair interactions.

Aggregate repeated tables on a pair before counting it. The pair is
\emph{genuine}, or nonseparable, when
\begin{equation}\label{eq:mixed}
 J(Q)=Q(0,0)+Q(1,1)-Q(0,1)-Q(1,0)\ne0.
\end{equation}
A separable pair can be absorbed into its endpoint unaries without changing
the response or losing nonnegativity. Indeed, if $J(Q)=0$, put
$a_i=Q(i,0)-\min_kQ(k,0)$ and $b_j=\min_kQ(k,j)$. Then $a_i,b_j\ge0$
and $Q(i,j)=a_i+b_j$. The \emph{genuine graph} has precisely the pairs
with nonzero mixed difference as edges.

Treewidth always means ordinary graph treewidth of this genuine graph.
A width-two tree decomposition is a tree of bags of at most three vertices,
covering every edge, such that the bags containing any fixed vertex form a
connected subtree. Isolated variables may have singleton bags. No restriction
is imposed on the total number of hidden variables in a competitor.

Fixing an observed variable to a specified value is also called
\emph{clamping} that variable. Its incident pair tables become unary tables
on their other endpoints. This operation cannot increase treewidth.

Let $\mathcal R^{\Q}_{2,18}$ be the responses with at most eighteen genuine
pairs and ordinary treewidth at most two, and set
\begin{equation}\label{eq:distance}
 d_{18}(F)=\inf_{G\in\mathcal R^{\Q}_{2,18}}
       \|F-G\|_\infty,\qquad
 \|F-G\|_\infty=\max_{x\in\B^4}|F(x)-G(x)|.
\end{equation}
We do not identify tables differing by an additive constant. In particular,
an unrestricted signed offset is not allowed. A target is any nonnegative
rational sixteen-entry table unless a theorem assumes a parity gap. Rows
are in binary order $0000,0001,\ldots,1111$, with $x_0$ most significant.
The symbols $e_i$ denote coordinate unit vectors and $\xor$ denotes addition
modulo two in each coordinate.

\begin{lemma}[Finite-real bridge]\label{lem:density}
Replacing rational primitive cells by finite nonnegative real cells does not
change the infimum in \eqref{eq:distance}.
\end{lemma}
\begin{proof}
Take a finite-real presentation, aggregate repeated pairs and absorb separable
pairs by the preceding formula. The remaining host has at most eighteen
edges and width at most two. Approximate its finitely many nonnegative cells,
unaries and constant by nonnegative rationals. If $N$ summands occur in a
complete energy and each cell changes by at most $\eta$, every complete energy
changes by at most $N\eta$. The minimum changes by at most the same amount:
apply the two energy inequalities to an old and a new minimizing state.
No edge outside the retained host is introduced, and some retained tables
may become separable, which only removes genuine edges. Thus rational
responses approach the given response uniformly within the same constraints.
The opposite infimum inequality follows from inclusion of the rational class.
\end{proof}

Appendix~\ref{app:attainment} proves the stronger fact that this common
infimum is attained by a rational network. Neither statement says that the
original denominator grid is preserved.

\subsection{Parity and local faces}

Let $\Eset$ and $\Oset$ denote even- and odd-parity rows. An even-preferred
target has strict parity gap
\begin{equation}\label{eq:gap}
 \Delta=\min_{x\in\Oset}F(x)-\max_{x\in\Eset}F(x)>0.
\end{equation}
An odd-preferred target is reduced to this convention by complementing one
coordinate, which preserves cells, errors, genuine pair counts and width.
If $\|F-G\|_\infty\le\eps$, the gap of $G$ is at least
$\Delta-2\eps$. This is the source of the strict threshold $\Delta/2$.

For a ternary table $f$, a \emph{face margin} is the sum of its two
odd-parity values on a square face minus the sum of its two even-parity
values there. There are six faces. Positive face margins are weaker than
separating all odd values from all even values. The distinction matters
when the four-variable problem is decomposed into ternary blocks.

\subsection{The exact interfaces used from the companion papers}

The following statements are imported candidate theorems, with their exact
sources included in the support. They are not proved again here. Their
conditional use is confined to the results explicitly citing them.

\begin{proposition}[Minimum-scope parity graph, imported P1]\label{imp:parity}
For $n\ge3$, a nonnegative rational response on $n$ observed Boolean variables with a strict
parity gap, realized at ordinary treewidth at most two, needs at least
$4n-9$ hidden variables and $9(n-2)$ genuine pairs. At exactly $9(n-2)$
pairs its genuine graph, after isolated hidden vertices are removed, is a
Sun tree. In particular, for $n=4$ and at most eighteen pairs it is two Suns
joined at one connector, with seven hidden variables.
\end{proposition}
The source is \cite[Theorem~1.1, Sections~2--4]{parity}. A \emph{Sun} has
three hidden vertices forming a triangle. Its three ports correspond to the
three distinct triangle edges; each port is joined to both endpoints of
its edge. It has nine genuine pairs. Two such graphs sharing exactly one
port form the \emph{double Sun}. In the source definition, shared ports
are hidden and unshared ports are boundary variables. Thus the shared
connector is hidden in the four-observed-variable problem.

\begin{proposition}[Strict-face ternary synthesis, imported P2]\label{imp:ternary}
Let $f:\B^3\to\Q_{\ge0}$ have six positive even-preferred face margins.
It has a nonnegative width-two realization if and only if
\begin{equation}\label{eq:neighbor}
 f(s)\le\sum_{i=1}^3 f(s\xor e_i)\quad\text{for every }s\in\B^3
\end{equation}
and some even row $d$ passes the following test. Put
$p=f(d)$, $U_i=f(d\xor e_i)$,
$\lambda_i=f(d\xor(111\xor e_i))$ and $t=f(d\xor111)$. Then
\begin{equation}\label{eq:ternary-capacity}
 \sum_{i=1}^3\max(0,U_i-p,t-\lambda_i)
                      \le \sum_{i=1}^3\lambda_i-p.
\end{equation}
A passing center gives an exact rational literal Sun presentation.
\end{proposition}
This is \cite[Theorem~12.13(2), Lemma~12.12 and
Lemmas~12.2, 12.8--12.10]{compression}. An equivalent statement is
\cite[Proposition~1.2]{nonflat}. We retain the full test when constructing
blocks. Later lower bounds use only its necessary capacity inequality.

The source proof gives this inequality a transport interpretation
\cite[Lemma~12.12]{compression}. A nonnegative $3\times3$ array with
forbidden diagonal has column capacities $\lambda_i$ and prescribed total
$\sum_i\lambda_i-p$; row $i$ requires at least
$\max(0,U_i-p,t-\lambda_i)$. The inequality says that the total required
amount does not exceed the available amount. The face and neighbor
hypotheses are also needed: the capacity comparison is not a synthesis
criterion on its own.

\begin{proposition}[Strict ternary resources, imported R]\label{imp:resource}
A finite signed-real unary/pair presentation of a ternary response with six
strict even-preferred face margins, at ordinary treewidth at most two, needs
at least nine genuine pairs and three nonisolated hidden variables.
\end{proposition}
The source is \cite[Theorem~13.1]{compression}. The signed-real scope of this
resource theorem does not enlarge the nonnegative domain of
Proposition~\ref{imp:ternary} or of the distance \eqref{eq:distance}.

\section{Exact optimization while the parity gap remains strict}
\label{st:section}

An approximation of radius smaller than $\Delta/2$ preserves the preferred
parity of the target. This elementary observation has a strong consequence
at the eighteen-pair budget: Import~\ref{imp:parity} fixes the interaction
graph of every possible approximant. The remaining problem is to optimize
the two local response tables on that graph. We first explain why their
connector and local hypotheses are controlled, and then turn the resulting
finite alternatives into exact linear programs.

\begin{theorem}[The strict-regime alternative]
\label{st:main}
Assume Imports~\ref{imp:parity} and~\ref{imp:ternary}. For every
nonnegative rational target $F$ with strict gap $\Delta>0$ as in
Section~\ref{sec:model}, a finite exact rational procedure returns one
of the following:
\begin{enumerate}
\item the exact value $d_{18}(F)<\Delta/2$, a rational attaining
presentation with seven hidden variables and eighteen genuine pairs, a
width-two tree decomposition, and a matching rational lower certificate;
\item a rational certificate excluding every admissible presentation of
error strictly smaller than $\Delta/2$.
\end{enumerate}
The second output asserts neither the value of $d_{18}(F)$ at or above
$\Delta/2$ nor an attaining presentation there. The procedure uses three
boundary splits and four local centers in each of two blocks, giving
forty-eight roots. Each root has at most $2^8$ complete choices of odd-row
branches. No bound on practical running time or preservation of the
target's original rational grid is asserted.
\end{theorem}

The proof concerns rational primitive cells first. Lemma~\ref{lem:density}
then gives the same infimum and strict exclusion for finite-real
nonnegative cells. The two structural imports retain their stated
conditional status; the reduction does not prove them anew
\cite{parity,compression,nonflat}.

\subsection{The forced graph and its connector}
\label{st:graph}

Recall the Sun and double Sun defined in Section~\ref{sec:model}.
In a double Sun the shared port $q$ is hidden and the four other ports
are observed. It has seven hidden
variables and eighteen pair edges. Figure~\ref{st:figure} shows this
graph. Its three possible labelled boundary splits are
$x_0x_1\mid x_2x_3$, $x_0x_2\mid x_1x_3$, and
$x_0x_3\mid x_1x_2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.85,
  observed/.style={circle,draw,fill=white,minimum size=5mm,inner sep=0pt},
  hidden/.style={circle,draw,fill=black,minimum size=2.5mm,inner sep=0pt}]
\node[hidden,label=below left:$u_1$] (u1) at (-3,0) {};
\node[hidden,label=above:$u_2$] (u2) at (-2,1.3) {};
\node[hidden,label=below right:$u_3$] (u3) at (-1,0) {};
\node[observed,label=above left:$a$] (a) at (-3.5,1.5) {};
\node[observed,label=below:$b$] (b) at (-2,-1.1) {};
\node[hidden,label=above:$q$] (q) at (0,1.5) {};
\node[hidden,label=below left:$v_1$] (v1) at (1,0) {};
\node[hidden,label=above:$v_2$] (v2) at (2,1.3) {};
\node[hidden,label=below right:$v_3$] (v3) at (3,0) {};
\node[observed,label=above right:$c$] (c) at (3.5,1.5) {};
\node[observed,label=below:$d$] (d) at (2,-1.1) {};
\draw (u1)--(u2)--(u3)--(u1);
\draw (a)--(u1) (a)--(u2) (b)--(u1) (b)--(u3)
      (q)--(u2) (q)--(u3);
\draw (v1)--(v2)--(v3)--(v1);
\draw (q)--(v1) (q)--(v2) (c)--(v2) (c)--(v3)
      (d)--(v1) (d)--(v3);
\end{tikzpicture}
\caption{A double Sun on the split $ab\mid cd$. Open vertices are
observed and filled vertices are hidden. Minimizing the three private
hidden variables in each block leaves a two-state connector $q$.}
\label{st:figure}
\end{figure}

Let a competitor $G$ have error $\eps<\Delta/2$. Its gap is at least
$\Delta-2\eps>0$. Apply the nonnegative normalization of
Section~\ref{sec:model}: repeated pair tables are aggregated, separable
pairs are absorbed into the retained constant and unaries, and hidden
isolates are minimized into the constant. Import~\ref{imp:parity} then
forces the double-Sun graph on one of the three splits. Assign each
remaining unary and the retained constant exactly once to an incident
block; a connector unary can be assigned to either block. Minimizing
the private variables gives nonnegative rational ternary tables $A,B$ with
\begin{equation}
\label{st:factorization}
 G(a,b,c,d)=\min_{q\in\B}E_q(a,b,c,d),\qquad
 E_q(a,b,c,d)=A(a,b,q)+B(q,c,d).
\end{equation}
This assignment retains every absolute boundary value.

\begin{lemma}[Preferred connector]
\label{st:connector}
If the response in~\eqref{st:factorization} has a strict even-preferred
gap, then, after possibly complementing $q$, every even boundary row has
the unique minimizing connector $q=a\xor b$.
\end{lemma}

\begin{proof}
For $r\in\B$, take the union $Q_r$ of the minimizing connector sets of
all even rows with $a\xor b=r$. Both unions are nonempty. Suppose that
an even row $(a,b,c,d)$ and an even row $(a',b',c',d')$ of opposite
left-pair parity have a common minimizing connector $q$. Exchanging their
right pairs gives two odd rows and the identity
\[
 E_q(a,b,c',d')+E_q(a',b',c,d)
 =G(a,b,c,d)+G(a',b',c',d').
\]
Each crossed response is no larger than its displayed branch energy.
Their sum would therefore be no larger than the sum of the two preferred
responses. Strict parity says that each crossed response exceeds each
preferred response, a contradiction. Thus $Q_0$ and $Q_1$ are disjoint
nonempty subsets of a two-element set. They are complementary singletons.
Complement $q$ if needed to make $Q_r=\{r\}$.
\end{proof}

The lemma concerns the connector only. It does not assert uniqueness of
the private hidden minimizers. Odd rows may have ties between the two
connector states.

\subsection{Why the local synthesis hypotheses hold}
\label{st:faces}

For the face margins defined in Section~\ref{sec:model}, write
\[
 \gamma_D(f)=\sum_{s\in D,\,s\text{ odd}} f(s)
             -\sum_{s\in D,\,s\text{ even}} f(s).
\]
Parity here is the parity of all three local coordinates.

\begin{lemma}[Local face completion]
\label{st:completion}
For a competitor of error $\eps<\Delta/2$, the normalized tables in
\eqref{st:factorization} satisfy
\begin{equation}
\label{st:facebound}
 \gamma_D(A),\ \gamma_D(B)\ \ge 2\Delta-4\eps>0
\end{equation}
on each of their respective faces.
\end{lemma}

\begin{proof}
Complete a row $(a,b,q)$ of $A$ by $(c,d)=(q,0)$. The selected $B$-row
$(q,q,0)$ is even, and the parity of the completed boundary row equals
the parity of $(a,b,q)$. On a local even row, Lemma~\ref{st:connector}
says that the selected branch equals the global response and is at most
$\max_{\Eset}F+\eps$. On a local odd row, its branch energy is at least
the global response and hence at least $\min_{\Oset}F-\eps$.

In the alternating sum around any $A$-face, each selected $B$-entry
occurs equally often with both signs. For a face fixing $q$ it is the
same entry throughout. For a face varying $q$, each of its two entries
occurs once with each sign. The $B$ contributions therefore cancel.
The two odd lower bounds minus the two even upper bounds give
$2\Delta-4\eps$. Completing a $B$-row with $(a,b)=(q,0)$ proves the
same assertion for $B$.
\end{proof}

Import~\ref{imp:ternary} now applies to both local response tables. We
recall its numerical content, since it is the local physical constraint
in the optimization. For a nonnegative rational ternary table with six
strict margins, realization is equivalent to the eight neighbor-sum
inequalities
\begin{equation}
\label{st:neighbors}
 f(s)\le\sum_{\dist(s,t)=1}f(t)\qquad(s\in\B^3)
\end{equation}
and one passing even center. For such a center $d\in\B^3$, put
\begin{equation}
\label{st:centerdata}
 p=f(d),\quad U_i=f(d\xor e_i),\quad
 \lambda_i=f\bigl(d\xor(111\xor e_i)\bigr),\quad t=f(d\xor111),
 \qquad i=1,2,3.
\end{equation}
Here $e_i$ flips the $i$th local coordinate and $111$ flips all three.
The center passes precisely when
\begin{equation}
\label{st:capacity}
 \sum_{i=1}^3\max(0,U_i-p,t-\lambda_i)
       \le\sum_{i=1}^3\lambda_i-p.
\end{equation}
These are the ternary capacity and synthesis conditions of
\cite[Theorem~12.13]{compression}, restated in~\cite{nonflat}. A passing
center supplies a rational nonnegative literal Sun. The choice of center
is part of the finite alternatives; fixing a single center in advance
would lose coverage.

\subsection{The finite linear programs}
\label{st:programs}

Choose a boundary split and an even center for each block. Each block
has four even centers, so there are $3\cdot4\cdot4=48$ choices, which
we call \emph{roots}. At a root the variables are the sixteen entries
of $A,B$, three auxiliary capacity variables per block, and $\eps$:
twenty-three nonnegative rational variables in total. The capacity
condition~\eqref{st:capacity} is exactly the linear feasibility condition
\begin{equation}
\label{st:epigraph}
 z_i\ge0,\qquad z_i\ge U_i-p,\qquad z_i\ge t-\lambda_i,
 \qquad \sum_i z_i\le\sum_i\lambda_i-p.
\end{equation}
Indeed each feasible $z_i$ is at least the corresponding maximum, and
the maxima themselves give a feasible choice whenever~\eqref{st:capacity}
holds.

Impose~\eqref{st:neighbors} and~\eqref{st:epigraph} on both blocks.
For every boundary row and both connector states impose
\begin{equation}
\label{st:lowerbox}
 E_q(x)\ge F(x)-\eps.
\end{equation}
For an even row let $q_0=a\xor b$ and impose
\begin{equation}
\label{st:evenbox}
 E_{q_0}(x)\le F(x)+\eps,\qquad
 E_{1-q_0}(x)\ge E_{q_0}(x).
\end{equation}
For an odd row the upper box condition is the disjunction
\begin{equation}
\label{st:odddisjunction}
 E_0(x)\le F(x)+\eps\quad\hbox{or}\quad E_1(x)\le F(x)+\eps.
\end{equation}
Retain also the twelve linear inequalities
$\gamma_D(f)\ge2\Delta-4\eps$ from~\eqref{st:facebound}.
Every physical competitor of error below the threshold satisfies all
these conditions. The additional lower rows on even wrong branches and
the explicit face rows are useful redundant constraints in that regime.

There are eight odd rows. Choosing one of the two upper inequalities in
\eqref{st:odddisjunction} on each row produces at most $2^8=256$ linear
programs per root. A row with a tie belongs to either choice; uniqueness
is never required. Each program minimizes $\eps$. We do not impose an
upper cap on $\eps$ in these programs. With $M=\max_x F(x)$, every
complete choice is feasible at $\eps=M$ and $A=B=z=0$. Its objective is
bounded below by zero. Standard rational linear programming therefore
gives an attained rational minimum and exact rational dual bounds
\cite{schrijver}. Solving the finitely many programs gives a finite
exact procedure. The programs outside the strict regime serve this
optimization argument; they are not a physical characterization there.

\begin{proof}[Proof of Theorem~\ref{st:main}]
Let $r$ be the least of the finitely many program optima. Any admissible
competitor of error $e<\Delta/2$ maps to one of the programs: the gap and
Import~\ref{imp:parity} select a split; Lemma~\ref{st:connector} supplies
its connector gauge; Lemma~\ref{st:completion} and
Import~\ref{imp:ternary} provide passing centers; and a minimizing
connector on each odd row supplies valid choices in
\eqref{st:odddisjunction}. Consequently $r\le e$ for every such competitor.

Suppose first that $r<\Delta/2$, and take a rational optimal point of a
program attaining $r$. Its local faces are strict by the retained face
rows. Equations~\eqref{st:neighbors} and~\eqref{st:epigraph}, together
with Import~\ref{imp:ternary}, synthesize its two local tables by literal
nonnegative rational Suns. Glue their $q$ ports. On even rows,
\eqref{st:evenbox} makes the preferred branch the minimum. On odd rows,
\eqref{st:lowerbox} and the selected upper inequality put the minimum
in the box $[F-r,F+r]$. Hence the glued response has error at most $r$.
Every competitor outside the strict regime has error at least
$\Delta/2>r$, and every competitor inside it has error at least $r$.
Thus $d_{18}(F)=r$, with an attaining rational presentation.

The synthesized graph has at most the eighteen Sun edges and seven hidden
variables. Its response has gap at least $\Delta-2r>0$, so
Import~\ref{imp:parity} forces all eighteen pairs to be genuine. A
width-two decomposition is explicit: in each Sun use the private triangle
as a central bag and attach one bag containing each port and its two
neighbors. Join the two bags containing $q$, one from each Sun. The bag
graph is a tree, all edges are covered, and the bags containing any
vertex are connected. Every bag has size three.

If instead $r\ge\Delta/2$, the first implication excludes every admissible
competitor of error strictly below $\Delta/2$. Exact dual bounds for all
the programs certify that implication as described below. This case
supplies no attaining presentation at the threshold. Finally,
Lemma~\ref{lem:density} extends the infimum and exclusion statements to
finite-real nonnegative primitive cells; the rational witness in the first
case remains an attainer for that enlarged class.
\end{proof}

\subsection{What a lower certificate proves}
\label{st:certificates}

A complete list of the $256$ odd-row choices is not necessary when a
partial choice already proves the desired lower bound. Represent the
alternatives by a binary tree at each of the forty-eight roots. At an
internal node choose a previously unchosen odd row, and give both children
corresponding to its two upper inequalities. At a leaf retain the root
constraints and the upper inequalities chosen along its path. Every
physical strict-regime competitor follows at least one path to a leaf.
A leaf can occur before all eight choices have been made.

Write a leaf's inequalities as $Hv\ge b$, including the rows expressing
nonnegativity of all variables. Let $c$ be the coordinate vector selecting
$\eps$. A leaf certificate is a rational vector $y\ge0$ satisfying
\begin{equation}
\label{st:dual}
 H^{\mathsf T}y=c,\qquad y^{\mathsf T}b\ge\rho,
\end{equation}
where $\rho$ is the global claimed lower bound. It proves
\[
 \eps=c^{\mathsf T}v=y^{\mathsf T}Hv\ge y^{\mathsf T}b\ge\rho.
\]
The conventional dual form $A^{\mathsf T}y\le c$ treats $v\ge0$
implicitly; its coordinate slack is equivalent to the weights on our
explicit nonnegativity rows. Thus~\eqref{st:dual} is the ordinary
rational LP certificate in an equality convention.

Coverage is part of the certificate. All three splits and all sixteen
center pairs must occur, and every internal node must include both
children. Checking one favored topology, omitting an alternative center,
or keeping only one child would leave a possible competitor uncovered.
At each leaf a checker can reconstruct $H,b$ from $F$, the split, centers,
and ancestor choices, then verify the rational coefficient identity and
right-hand side in~\eqref{st:dual}. This lower verification does not
require the optimizer's constraint generator or a floating-point solver.

For the first output of Theorem~\ref{st:main}, take $\rho=r$ and
combine the lower forest with the separately evaluated literal attaining
network. The lower certificate alone proves no physical upper bound.
For the second output take $\rho=\Delta/2$ and supply no network.
In particular, a feasible auxiliary LP point at $\eps=\Delta/2$ is
not an asserted physical attainer. An exhausted computational resource
limit is neither of these mathematical outputs.

\subsection{A short capacity certificate and a worked example}
\label{st:examplepart}

The general forest is useful when the odd-row minimum controls the
answer. Some targets admit a much shorter lower certificate. The next
inequality follows directly from the local capacity test and works on
all three topologies simultaneously. The means below are uniform averages
over the eight rows in the indicated parity class.

\begin{proposition}[Mean-cost obstruction]
\label{st:mean}
Assume Imports~\ref{imp:parity} and~\ref{imp:ternary}.
Every admissible response with a strict even-preferred gap satisfies
\begin{equation}
\label{st:meanineq}
 3\operatorname{mean}_{\Oset}G\le4\operatorname{mean}_{\Eset}G.
\end{equation}
Consequently, for the target $F$, put
\[
 L(F)=\max\left(0,
 \frac{3\operatorname{mean}_{\Oset}F
       -4\operatorname{mean}_{\Eset}F}{7}\right).
\]
Then $d_{18}(F)\ge\min\{L(F),\Delta/2\}$.
\end{proposition}

\begin{proof}
Apply the double-Sun reduction to $G$ itself, with target $G$ and
approximation error zero. For one local table at a passing center, write
$S_E=p+\sum_i\lambda_i$ and $S_O=t+\sum_iU_i$ for its even and odd
sums. The capacity inequality implies
\[
 \sum_i U_i\le S_E+p,\qquad 3t\le2S_E-3p.
\]
For the first inequality sum the three lower demands $U_i-p$; for the
second sum $t-\lambda_i$. In both cases the total demand is at most
$\sum_i\lambda_i-p=S_E-2p$. Thus $S_O\le5S_E/3$.

For the double Sun let $S_E^A,S_O^A,S_E^B,S_O^B$ be these sums in its
two blocks. Every local even entry appears twice among the eight
preferred branch energies, so
\[
 \sum_{x\in\Eset}G(x)=2(S_E^A+S_E^B).
\]
On an odd row the minimum of the two connector energies is at most their
average. Across all odd rows and both branches, each local entry appears
twice. Therefore
\[
 \sum_{x\in\Oset}G(x)
 \le S_E^A+S_O^A+S_E^B+S_O^B
 \le\frac83(S_E^A+S_E^B).
\]
This proves~\eqref{st:meanineq}. A competitor of error
$\eps<\Delta/2$ remains strict, and substitution of its error box in
\eqref{st:meanineq} gives
$7\eps\ge3\operatorname{mean}_{\Oset}F-
4\operatorname{mean}_{\Eset}F$. Every other competitor already has
error at least $\Delta/2$, proving the clipped bound. The finite-real
version follows from Lemma~\ref{lem:density}.
\end{proof}

\begin{example}[Capacity-active error $1/2$]
\label{st:halfexample}
Assume Imports~\ref{imp:parity} and~\ref{imp:ternary}.
Write $\pi(x)=x_0\xor x_1\xor x_2\xor x_3$ as a value in $\B$, and set
\[
 G(x)=6+\tfrac14(-1)^{x_0}+2\pi(x),\qquad
 F(x)=G(x)+\tfrac12(2\pi(x)-1).
\]
The values of $F$ are
\[
\begin{array}{c|cc}
 &x_0=0&x_0=1\\ \hline
 x\in\Eset&23/4&21/4\\
 x\in\Oset&35/4&33/4
\end{array}
\]
and its gap is $\Delta=5/2$. Its even and odd means are respectively
$11/2$ and $17/2$, so Proposition~\ref{st:mean} gives
\[
 L(F)=\frac{3(17/2)-4(11/2)}7=\frac12<\frac\Delta2=\frac54.
\]

To realize the displayed $G$, take the split $ab\mid cd$ with $a=x_0$
and use the local tables
\[
 A(a,b,q)=3+\tfrac14(-1)^a+2\pi_3(a,b,q),\qquad
 B(q,c,d)=3+2\pi_3(q,c,d),
\]
where $\pi_3$ is the parity of the three local bits. They are
nonnegative, and every face margin is $4$. Their neighbor inequalities
have slack $4$ at odd rows and $12$ at even rows. For $A$ at center
$000$, with coordinates ordered $(a,b,q)$, the data
in~\eqref{st:centerdata} are
\[
 p=\frac{13}4,\quad
 (\lambda_1,\lambda_2,\lambda_3)=\frac14(13,11,11),\quad
 (U_1,U_2,U_3)=\frac14(19,21,21),\quad t=\frac{19}4.
\]
The three demands are $3/2,2,2$, whose sum $11/2$ equals the
capacity $\sum_i\lambda_i-p$. For $B$, the data are $p=3$,
$\lambda_i=3$, $U_i=5$, $t=5$; demand and capacity both equal $6$.
Import~\ref{imp:ternary} therefore constructs both literal Suns.

On an even boundary row, $q=a\xor b$ makes both local parities zero,
and the other connector makes both one. On an odd boundary row, the two
local parities are opposite for either connector. Their minimum is
therefore precisely the stated $G$: both connector states tie on every
odd row. Since $\|F-G\|_\infty=1/2$, the short mean certificate is
matching and, under those imports, $d_{18}(F)=1/2$.
\end{example}

For a fixed connector sector, the four preferred values of a double Sun
form a two-by-two additive table: the sum on one diagonal equals the
sum on the other. These identities give simple topology-specific lower
bounds, but the preferred values in Example~\ref{st:halfexample} already
have that form on each split, although its optimum is positive.
Neither these identities nor Proposition~\ref{st:mean} is a general
distance formula. For instance, the following target (stored in the support
as \nolinkurl{high_nonflat}) has even values $30$ and
odd values
\[
 40,44,52,41,47,49,43,46
\]
in increasing binary row order. Under Imports~\ref{imp:parity}
and~\ref{imp:ternary}, it has gap $10$ and exact error $35/9$.
Its certificate has forty-eight roots and fifty-two leaves, with genuine
odd-row branching. Its local attainer also has an odd entry below an
even entry, illustrating why face-sum strictness cannot be replaced by
entrywise local parity separation. The accompanying support gives the
exact forest and literal network; this instance illustrates the general
procedure rather than supplying its coverage proof.

The threshold in Theorem~\ref{st:main} is a boundary of this reduction.
At error $\Delta/2$ the global gap can vanish, so the double-Sun
classification need no longer cover all competitors. The following
sections use constructions and inequalities that remain useful after
that loss of strictness.

\section{Universal assignment inequalities}\label{sec:exchange}

The strict-regime algorithm uses the graph classification. We now obtain
lower bounds without a graph assumption. The mechanism is to recombine four
complete minimizing assignments so that the two outputs use no primitive
cell more often than the inputs did. This is a concrete instance of the
expressibility-preservation methodology discussed in Section~\ref{sec:intro}.

Given four bits, output their strict majority twice if one exists. In a
two-zero, two-one tie, output the first input bit and its complement. Apply
this rule coordinatewise to rows $x^1,x^2,x^3,x^4$ to obtain two rows $y,z$.

\begin{proposition}[Cell domination]\label{prop:exchange}
Every response $G$ of a finite network with nonnegative unary and pair cells
and retained nonnegative constant satisfies
\begin{equation}\label{eq:four-two}
 G(y)+G(z)\le\sum_{j=1}^4G(x^j).
\end{equation}
The statement permits arbitrary hidden count, arbitrary graph and finite
real cells. Input rows may repeat and their minimizers need not be unique.
\end{proposition}
\begin{proof}
Choose an actual complete minimizer at each input row and apply the rule
also to the hidden coordinates. Consider two columns of these assignments.
If both have strict majorities, the two majority bits occur together at
least twice: each column has at most one exception among four positions.
If one column is balanced, each of its two bits occurs with the other
column's majority at least once. If both columns are balanced and equal or
complementary, the first-bit tie rule respects that relation and outputs
each allowed pair once; each was available twice. In the remaining balanced
case the input pairs are $00,01,10,11$ once each, so both output cells are
available. Thus every output pair cell occurs no more often than among the
inputs. The analogous unary assertion is immediate. The constant is used
twice instead of four times. Nonnegativity gives the energy inequality,
and minimizing the two output energies proves \eqref{eq:four-two}.
\end{proof}

For the four neighbors of a cube row $p$, every observed column has the bit
of $p$ as a strict majority. Hence both outputs equal $p$ and
\begin{equation}\label{eq:corner}
 2G(p)\le\sum_{i=0}^3G(p\xor e_i).
\end{equation}
If $\|F-G\|_\infty\le\eps$, this yields the corner lower certificate
\begin{equation}\label{eq:corner-lower}
 \eps\ge\delta_p(F):=
 \frac{2F(p)-\sum_{i=0}^3F(p\xor e_i)}6.
\end{equation}
Zero may be included when taking the maximum over $p$. More generally, cancel
identical input and output terms in \eqref{eq:four-two} and write the result
as $a^TG\le0$. Then
\begin{equation}\label{eq:normal-lower}
 \eps\ge \frac{a^TF}{\|a\|_1}\quad\text{when }a^TF>0.
\end{equation}
Cancellation comes first. A three-input majority inequality has denominator
four, not six. Repeated input rows count with multiplicity before cancellation.
A checker can reconstruct $a$ from the four input rows and the stated rule;
it need not trust a supplied normal vector.

The baseline is essential. Adding a constant $k$ changes the sides of
\eqref{eq:four-two} by $2k$ and $4k$. In particular the constant response
$-1$ violates the inequality. It is not an inequality modulo an arbitrary
offset. After dividing by two, it compares average output cost with twice
average input cost. This slope form has modern approximation-algebra
antecedents \cite{pluri,bcr}; the elementary proof above is the support for
the particular inequality used here.

\subsection{The five four-variable forms}

\begin{proposition}\label{prop:catalogue}
After cancellation, discard normals with no positive coefficient, whose
inequalities follow from $G\ge0$. The operation
\eqref{eq:four-two} then produces exactly 336 distinct integer normals
on four observed bits. Coordinate permutations and bit complementations
partition them into the five classes in Table~\ref{tab:orbits}.
\end{proposition}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.34\textwidth}p{.49\textwidth}r@{}}
\toprule
Form & Representative & Count\\\midrule
Majority, four minority coordinates & $G(12)\le G(0)+G(13)+G(14)$ &96\\
Majority, three minority coordinates & $G(8)\le G(0)+G(9)+G(10)$ &64\\
Outputs at distance two & $G(8)+G(11)\le G(0)+G(9)+G(10)+G(15)$ &96\\
Outputs at distance three & $G(8)+G(15)\le G(0)+G(11)+G(13)+G(14)$ &64\\
Coincident outputs & $2G(8)\le G(0)+G(9)+G(10)+G(12)$ &16\\\bottomrule
\end{tabular}
\caption{Rows denote their four-bit binary encodings. Ordered inputs giving
the representatives are, respectively, $(0,0,13,14)$, $(0,0,9,10)$,
$(0,9,10,15)$, $(0,11,13,14)$ and $(0,9,10,12)$.}\label{tab:orbits}
\end{table}

\begin{proof}
If an output cancels an input, the remaining output is the coordinatewise
majority of the three remaining inputs. In a strict-majority column, removing
one output leaves the same majority of three; in a tie column the other
output becomes that majority. A nontrivial inequality requires the three
remaining rows to differ from the majority in nonempty, disjoint coordinate
sets. Their sizes are $(1,1,1)$ or $(2,1,1)$. There are $16\cdot4=64$
and $16\binom42=96$ respective choices; the order of the right-hand terms
does not affect the normal.

If the two outputs coincide, every column has a strict majority. The input
disagreement sets are disjoint. A row equal to the output leads to the
previous cancellation case. Otherwise all four disagreement sets are
nonempty and hence are the four singletons. This is the corner form, with
sixteen choices of output.

For distinct outputs without cancellation let $k$ be their Hamming distance,
the number of balanced columns. Complement coordinates so the first output
is zero and the second is one exactly in those $k$ columns. The first input
is zero in all balanced columns, by the tie rule. To avoid being the first
output it needs a minority in a strict-majority column, so $k\le3$.
There are at most $4-k$ minority occurrences in all strict columns.

For $k=1$, every input needs such an occurrence to avoid both outputs,
but only three are available. For $k=2$, the last three input patterns in
the balanced columns must be $01,10,11$; otherwise all four need a strict
minority, with only two available. The $00$ and $11$ inputs consume the
two strict minorities separately. Each of the $16\binom42/2=48$ unordered
output pairs has two such choices, giving 96 normals. For $k=3$, the first
input consumes the sole strict minority. The others avoid $000,111$ and
have two ones in each column, so they are $011,101,110$. Each of the
$16\binom43/2=32$ output pairs has two minority choices, giving 64 normals.
These descriptions are disjoint and exhaustive, and the displayed witnesses
show occurrence of each class. The counts sum to 336.
\end{proof}

This is a catalogue for one specified operation. We do not claim that its
cone is the full set of nonnegative pair-network responses. Section~\ref{wf:section}
will show that it does not even settle the width-two fitting problem.

\subsection{The half-gap threshold is reached}

The threshold in the strict-regime theorem is a boundary of the graph
argument, not merely an unattained technical limit. The following elementary
family supplies exact errors at every rational ratio from one half upward.
Its network is not claimed resource-minimal.

\begin{proposition}\label{prop:threshold-family}
Let $\mu>0$, $0<\rho\le\mu$, and $-\rho<\tau\le\rho$ be rational.
Fix an odd row $p$ and define
\[
 F(x)=\begin{cases}
 \mu-\rho,&x\in\Eset,\\
 2\mu+\rho,&x=p,\\
 \mu+\tau,&x\in\Oset\setminus\{p\}.
 \end{cases}
\]
Its gap is $\Delta=\rho+\tau$, and $d_{18}(F)=\rho$. The value is
attained by a rational ten-pair network with five hidden variables and is
also the optimum with no graph or resource restriction, in the nonnegative
primitive-cost model. The ratios $\rho/\Delta$ range over all rational
values at least $1/2$.
\end{proposition}
\begin{proof}
At $p$, \eqref{eq:corner-lower} is exactly $\eps\ge\rho$. We construct
a response $G(p)=2\mu$, $G(x)=\mu$ otherwise. Its error is $\rho$ on
the even rows and at $p$, and $|\tau|\le\rho$ on the other odd rows.

Use a ternary block with ports $(a,b,q)$ and hidden bits $(u,w)$, whose five
pair tables in $00,01,10,11$ order are
\[
\begin{array}{c|ccccc}
\text{pair}&au&bw&qw&qu&uw\\\hline
\text{cells}&(0,3,0,0)&(0,2,0,0)&(0,3,1,0)&(0,1,1,0)&(1,0,0,3).
\end{array}
\]
Its complete energies are printed in Table~\ref{tab:five-block}; in particular
its response is three at port row $001$ and one elsewhere. Scale its cells
by $\mu/2$ and glue two copies on ports $(a,b,q)$ and $(c,q,d)$.
At observed row $0001$, connector zero makes the second block high and
connector one makes the first high. Both choices cost $2\mu$. At every
other row, some connector value makes both blocks low, with total $\mu$.
Each block is everywhere at least $\mu/2$, proving these are exact minima.

With observed labels $0,1,2,3$ and hidden labels $4,5,6,7,8$, take $q=4$,
the first private pair $(5,6)$ and the second $(7,8)$. A bag tree has bags
$\{4,5,6\}$, $\{0,5\}$, $\{1,6\}$, $\{3,7,8\}$,
$\{2,7\}$, $\{4,8\}$; attach the second and third to the first, the
fifth and sixth to the fourth, and join the first to the sixth. This covers
every table and has connected occurrences of each vertex. All ten tables
are genuine. Complementing an even number of observed bits moves $0001$
to any odd $p$ without affecting these properties. Finally
$\rho/(\rho+\tau)$ covers the stated range by varying $\tau$.
\end{proof}

\begin{table}[ht]\centering
\begin{tabular}{c|rrrr|r}
\toprule Port row & $uw=00$&$01$&$10$&$11$& Minimum\\\midrule
$000$&1&5&4&12&1\\$001$&3&3&4&8&3\\
$010$&1&3&4&10&1\\$011$&3&1&4&6&1\\
$100$&1&5&1&9&1\\$101$&3&3&1&5&1\\
$110$&1&3&1&7&1\\$111$&3&1&1&3&1\\\bottomrule
\end{tabular}
\caption{Literal finite proof of the five-pair block response. For example,
at ports $001$ and hidden state $00$, the only nonzero contributions are
$Q_{qw}(1,0)=1$, $Q_{qu}(1,0)=1$ and $Q_{uw}(0,0)=1$.}\label{tab:five-block}
\end{table}

\section{An exact region with seven pairs}\label{cp:section}

The corner bound can be sharp long after an approximation loses the target's
strict parity gap.  We first construct a response that is tight in that
bound, then use visible pair costs to fit the remaining rows.  The resulting
test is sufficient for exact approximation; it does not recognize every
target for which the corner bound is sharp.

\subsection{Preserving corner equality}

Fix a corner $p\in\B^4$, an observed coordinate $k$, and a row $c$ at Hamming
distance two from $p$.  For $r>0$, join one hidden bit $h$ to all four
observed bits with costs
\[
 Q_i(x_i,h)=r\,\mathbf1\{x_i\ne(c_i\xor h)\}.
\]
The minimized star response is
\begin{equation}\label{cp:star}
 S_c(x)=r\min\{\dist(x,c),4-\dist(x,c)\}.
\end{equation}
At $p$ its value is $2r$, and at each of the four neighbors of $p$ its
value is $r$.  Thus it attains equality in the corner inequality.  Replacing
$c$ by its complement does not change $S_c$.

Write $z=x\xor p$.  On each visible pair $(k,i)$, $i\ne k$, add a table
with cells $(A_i,0,0,D_i)$ in the $z$ coordinates, where $A_i,D_i\ge0$.
To see why these are the appropriate additions, consider a visible table
$(A,B,C,D)$ on any two coordinates.  Its contribution to
$2G(p)-\sum_jG(p\xor e_j)$ is $-B-C$.  Indeed the two untouched
coordinates contribute $2A$ to the neighbor sum, and the two flipped
coordinates contribute $B+C$.  Nonnegativity therefore preserves equality
exactly when $B=C=0$.  Visible costs add directly to the minimized response,
so this calculation involves no assumption about hidden minimizers.

Let $A=\sum_{i\ne k}A_i$.  The constructed response satisfies
\begin{equation}\label{cp:forced-rows}
 G(p)=2r+A,\qquad G(p\xor e_k)=r,\qquad
 G(p\xor e_i)=r+A-A_i\quad(i\ne k).
\end{equation}
The graph has four hidden spokes and three visible pairs.  Its bags
$\{h,k,i\}$, $i\ne k$, arranged in a path give a tree decomposition of
width two.  The spokes are genuine because $r>0$; visible pair $(k,i)$ is
genuine precisely when $A_i+D_i>0$.

For a target $F$, put $n_i=F(p\xor e_i)$ and let
\begin{equation}\label{cp:delta}
 \delta=\frac{2F(p)-\sum_i n_i}{6}.
\end{equation}
If $\delta>0$, attaining the corner lower bound forces the corner error to
be $-\delta$ and all four neighbor errors to be $+\delta$: equality is
required in all five signed error terms of the bound with total
coefficient norm six.  Equations
\eqref{cp:forced-rows} then force
\begin{equation}\label{cp:coefficients}
 r=n_k+\delta,\qquad
 A_i=\frac{n_j+n_l-n_i-n_k}{2},
 \quad \{i,j,l\}=\{0,1,2,3\}\setminus\{k\}.
\end{equation}
Conversely, these formulas give the required five errors identically.
For example, if $s_n=\sum_{i\ne k}n_i$, then
$A=(s_n-3n_k)/2$, and hence
$2r+A=(s_n+n_k)/2+2\delta=F(p)-\delta$.
Also $r+A-A_i=n_i+\delta$ for $i\ne k$.

Only the three $D_i$ remain free.  At a row with $z_k=0$ one must check
\begin{equation}\label{cp:fixed-check}
 \left|F(x)-S_c(x)-\sum_{\substack{i\ne k\\z_i=0}}A_i\right|
 \le\delta.
\end{equation}
At a row with $z_k=1$, let $I=\{i\ne k:z_i=1\}$.  Its response is
$S_c(x)+\sum_{i\in I}D_i$.  The empty set gives the already fixed neighbor
$p\xor e_k$; the seven nonempty sets give exactly
\begin{equation}\label{cp:subset-intervals}
 F(x)-\delta-S_c(x)\ \le\ \sum_{i\in I}D_i\
 \le\ F(x)+\delta-S_c(x),\qquad D_i\ge0.
\end{equation}
Thus a sixteen-row fitting question has reduced to seven intervals on
subset sums of three nonnegative numbers.

\subsection{A reversible three-variable capacity test}

The following elementary lemma solves this last subproblem, including its
boundary cases.  Its indices $1,2,3$ enumerate the three free coordinates;
they need not be the observed-coordinate labels.

\begin{lemma}[Three-variable capacity]\label{cp:capacity}
For each nonempty $I\subseteq\{1,2,3\}$, let $l_I,u_I$ be finite real
endpoints.  Seek $x_i\ge0$ with
$l_I\le\sum_{i\in I}x_i\le u_I$.  Put
$L_i=\max\{0,l_i\}$ and $U_i=u_i$.  Require every original interval to be
nonempty, $L_i\le U_i$, and
\begin{equation}\label{cp:pair-tests}
 u_{ij}\ge L_i+L_j,\qquad l_{ij}\le U_i+U_j\quad(i<j).
\end{equation}
In expressions indexed by $i$, let $\{j,k\}$ be its complementary pair.
Define
\begin{align}
 t_-={}&\max\left\{l_{123},\ \sum_i L_i,\
 L_i+l_{jk},\ l_{ij}+l_{ik}-U_i\ (i=1,2,3),\
 \frac{l_{12}+l_{13}+l_{23}}2\right\},\label{cp:tminus}\\
 t_+={}&\min\left\{u_{123},\ \sum_i U_i,\
 U_i+u_{jk},\ u_{ij}+u_{ik}-L_i\ (i=1,2,3),\
 \frac{u_{12}+u_{13}+u_{23}}2\right\}.\label{cp:tplus}
\end{align}
The system is feasible if and only if these interval and pair tests hold
and $t_-\le t_+$.  Rational endpoints admit a rational solution whenever
they admit any solution.
\end{lemma}

\begin{proof}
Fix a proposed total $t=x_1+x_2+x_3$.  The complementary pair bounds are
equivalent to
\begin{equation}\label{cp:individual-capacity}
 a_i(t):=\max\{L_i,t-u_{jk}\}\le x_i
 \le\min\{U_i,t-l_{jk}\}=:b_i(t).
\end{equation}
Three such intervals contain a tuple of total $t$ precisely when each
interval is nonempty and
\begin{equation}\label{cp:sum-capacity}
 \sum_i a_i(t)\le t\le\sum_i b_i(t).
\end{equation}
For sufficiency, start at $x_i=a_i(t)$ and distribute
$t-\sum_i a_i(t)$ successively into the capacities $b_i(t)-a_i(t)$.
The second inequality ensures enough total capacity; this procedure is
rational when the endpoints and $t$ are rational.

Comparing the two lower and the two upper terms in
\eqref{cp:individual-capacity} gives, besides the original interval tests,
\[
 t\ge L_i+l_{jk},\qquad t\le U_i+u_{jk}.
\]
Expand the left inequality in \eqref{cp:sum-capacity} by selecting one term
from each maximum.  Every one of its eight selected sums must be at most
$t$.  Similarly, the right inequality requires $t$ to be at most each
of the eight sums selected from the minima.  Grouping by the number of
selected terms containing $t$ gives
\[
\begin{array}{c|c|c}
 \text{number}&\sum_i a_i(t)\le t&t\le\sum_i b_i(t)\\ \hline
 0&t\ge\sum_i L_i&t\le\sum_i U_i\\
 1\text{, at }i&u_{jk}\ge L_j+L_k&l_{jk}\le U_j+U_k\\
 2\text{, at }j,k&t\le u_{ij}+u_{ik}-L_i&t\ge l_{ij}+l_{ik}-U_i\\
 3&t\le(u_{12}+u_{13}+u_{23})/2&t\ge(l_{12}+l_{13}+l_{23})/2.
\end{array}
\]
Together with the original total interval, these are exactly
\eqref{cp:pair-tests}--\eqref{cp:tplus}.  All expansions are equivalences.
For sufficiency choose $t=t_-$ and use the allocation just described.
\end{proof}

\begin{theorem}[An exact sufficient region]\label{cp:region}
Let $F\in\Q_{\ge0}^{16}$.  Suppose some choice of $p,k,c$ above has
$\delta>0$, $r>0$, $A_i\ge0$, passes \eqref{cp:fixed-check}, and its seven
intervals \eqref{cp:subset-intervals} pass Lemma~\ref{cp:capacity}.
Then
\[
 d_{18}(F)=\delta.
\]
A nonnegative rational network with one hidden bit, at most seven genuine
pairs and treewidth at most two attains this value.  Its error is optimal
even among finite nonnegative pair networks with unrestricted resources
and width.
\end{theorem}

\begin{proof}
The lemma supplies rational $D_i$.  The literal construction satisfies
every error interval, and \eqref{cp:forced-rows} attains error $\delta$
on the corner and its neighbors.  The universal corner lower bound
\eqref{eq:corner-lower} applies to every competing nonnegative pair
network and equals \eqref{cp:delta}.  The displayed graph supplies the
required resources and width.
\end{proof}

There are sixteen choices of $p$, four of $k$, and three complementary
pairs $\{c,\bar c\}$ at distance two from $p$.  Testing these $192$ branches
gives an exact sufficient recognizer.  Failure of every branch leaves the
general fitting problem unresolved.  Neither seven-pair minimality nor
inclusion of an entire earlier sufficient region is asserted.

\subsection{A full-dimensional region beyond half the gap}

\begin{example}\label{cp:interior-example}
Take $p=0001$, $k=0$, $c=0010$, $r=10$, and all six diagonal coefficients
$A_i=D_i=1$.  The response and target, in binary row order, are
\begin{align*}
 G_*={}&(12,23,1,12,21,12,10,21,21,10,12,21,12,1,23,12),\\
 F_*={}&(3,32,9,3,29,3,2,29,29,1,4,29,4,9,31,4).
\end{align*}
For instance $G_*(0001)=20+3=23$, while the four neighbor values are
$12,12,12,10$.  Their target values are $3,3,3,1$; thus
\[
 \delta=\frac{2\cdot32-(3+3+3+1)}6=9.
\]
The five corner and neighbor errors have magnitude $9$, and all eleven
remaining errors have magnitude $8$.  The target's largest even value is
$4$ and smallest odd value is $9$, so $\Delta(F_*)=5$.
\end{example}

\begin{corollary}[An open sixteen-dimensional set]\label{cp:open-ball}
Every rational $F'$ satisfying $\|F'-F_*\|_\infty<1/12$ is recognized by
the same $p,k,c$ branch.  All these targets are nonnegative, have a strict
even-preferred gap, and satisfy $d_{18}(F')>\Delta(F')/2$.
\end{corollary}

\begin{proof}
Put $\eta=\|F'-F_*\|_\infty$.  Formula~\eqref{cp:delta} changes $\delta$
by at most $\eta$; \eqref{cp:coefficients} changes $r$ by at most $2\eta$
and each $A_i$ by at most $2\eta$.  Retain $D_i=1$.  In
\eqref{cp:star} the integer multiplier of $r$ is at most two, so the star
changes by at most $4\eta$.  The total change in visible $A_i$ contributions
is at most $6\eta$.  Hence the constructed response changes by at most
$10\eta$ on every row.

The corner and its neighbors still have errors exactly $\delta'$ by
the forced identities.  On every other row the error is at most
$8+11\eta$, whereas $\delta'\ge9-\eta$.  The inequality
$\eta<1/12$ gives $8+11\eta<9-\eta$, so every interval still passes.
Also $r'>0$, $A_i'>0$ and all target values remain positive.  Finally
$5-2\eta\le\Delta(F')\le5+2\eta$, while $\delta'>8$ and
$\Delta(F')<6$.  This proves both strict parity and the claimed error
regime.
\end{proof}

The proof deliberately retains the positive diagonal tuple $(1,1,1)$.
An allocation rule may return a different tuple attaining the same error;
the perturbation argument uses the explicitly displayed witness.  Neither
the error $9$ nor the gap $5$ is constant throughout the ball.

\section{A sharp family governed by a ternary slice}\label{wf:section}

The preceding construction matches a lower inequality valid at every width.
There is another source of exact error: a clamped three-variable slice can
retain strict face margins even when the full four-variable parity gap no
longer controls an approximation.  Its ternary capacity restriction then
gives a stronger lower bound.  The error result below uses the ternary
import \ref{imp:ternary}; its resource refinement separately uses
\ref{imp:resource}.

\subsection{The slice obstruction}

For all parametric-family results below, let $T,H\in\Q$ satisfy
\begin{equation}\label{wf:domain}
 T>0,\qquad T/3\le H<T.
\end{equation}
Set
\begin{equation}\label{wf:parameters}
 a=\frac{3T-H}{8},\quad \beta=\frac{3H-T}{8},\quad
 \gamma=\frac{T-H}{2},\quad u=\frac{T+H}{4},\quad
 v=H+a,\quad \omega=T-a.
\end{equation}

\begin{lemma}[A strict ternary slice]\label{wf:slice}
Assume the ternary import \ref{imp:ternary}.  Every nonnegative finite
pair network of treewidth at most two whose ternary response approximates
\[
 f=(0,T,T,0,T,0,H,T)
\]
has uniform error at least $a$.  No bound on its number of pairs or hidden
variables is needed.
\end{lemma}

\begin{proof}
First take rational primitive cells.  Suppose the error is $\eps<a$.
The target's six even face margins are three copies of $2T-H$ and three
of $2T$.  Changing four entries by at most $\eps$ reduces a margin by at
most $4\eps$, and
\[
 2T-H-4a=(T-H)/2>0.
\]
All six response margins are therefore strict.  The ternary import
supplies an even center with cost $p$, three other even costs
$\lambda_1,\lambda_2,\lambda_3$, neighboring odd costs $U_i$, and
opposite odd cost $t$, satisfying
\begin{equation}\label{wf:capacity}
 \sum_{i=1}^3\max\{0,U_i-p,t-\lambda_i\}
 \le S-p,\qquad S=\sum_{i=1}^3\lambda_i.
\end{equation}
This is the necessary capacity part of the classification
\cite[Theorem~12.13(2), Lemma~12.12]{compression}.

If the center has target value zero, then $p\le\eps$ and
$S\le H+3\eps$.  Retain the $U_i-p$ term in each maximum to obtain
\[
 3(T-\eps)\le\sum_iU_i\le S+2p\le H+5\eps.
\]
Thus $\eps\ge(3T-H)/8=a$, a contradiction.  If the center has target
value $H$, then $p\ge H-\eps$ and $S\le3\eps$.  Retaining the
$t-\lambda_i$ terms gives
\[
 3(T-\eps)\le3t\le2S-p\le7\eps-H,
\]
and consequently
\[
 \eps\ge\frac{3T+H}{10}\ge a,
 \qquad \frac{3T+H}{10}-a=\frac{3(3H-T)}{40}\ge0.
\]
These cases cover all four even centers.  Finally, the finite-cell
argument of Lemma~\ref{lem:density} also applies to this ternary
presentation, with no bound needed on its finite size.  Normalize to
remove separable pairs and aggregate repeats, then approximate the
remaining nonnegative cells by rationals on the same graph.  If there
are $N$ summands, cell errors at most $\eta$ change every complete
energy, and hence its minimum, by at most $N\eta$.  Choose this change
smaller than $a-\eps$.  A finite-real competitor below $a$ would then
give a rational one below $a$, already excluded.  No signed-cell
extension of the ternary classification is used.
\end{proof}

\subsection{A literal attaining network on the whole parameter interval}

Define the four-variable target
\begin{equation}\label{wf:target}
 F_{T,H}=(0,T,T,0,T,0,H,T,T,2u,2u,T,2u,T,T,u).
\end{equation}
Every odd entry is $T$, and the largest even entry is $2u$, so its gap is
$\Delta=\gamma$.

The construction starts with a Sun on ports $1,2,3$ and private vertices
$4,5,6$. At $x_0=0$ its response is
$(a,\omega,\omega,a,\omega,a,v,\omega)$: all eight errors relative to
the corresponding target slice take values $a$ or $-a$. One additional
edge, $(0,4)$, charges $u$ precisely when $x_0=1$ and $x_4=0$, and
otherwise charges zero. It raises selected hidden states on the second
half of the table while leaving the first half unchanged. The tables below
implement this construction; the finite certificate verifies both halves
throughout the parameter interval.

Use observed vertices $0,1,2,3$, hidden vertices $4,5,6$,
zero unaries and zero constant, and the following ten pair tables.  Cells
are listed in $00,01,10,11$ order with the lower-numbered vertex first.
\begin{equation}\label{wf:ten-tables}
\begin{array}{c|c@{\qquad}c|c}
 \text{pair}&\text{cells}&\text{pair}&\text{cells}\\ \hline
 (1,4)&(0,v,0,0)&(3,4)&(0,0,0,\gamma)\\
 (1,5)&(0,u,u,0)&(4,5)&(0,0,0,v)\\
 (2,5)&(a,0,0,v)&(5,6)&(\beta,0,0,\omega)\\
 (2,6)&(\beta,0,0,\omega)&(4,6)&(\gamma,0,0,v)\\
 (3,6)&(u,0,0,v)&(0,4)&(0,0,u,0).
\end{array}
\end{equation}
All cells are nonnegative on \eqref{wf:domain}. Read the left column of
pair tables from top to bottom, then the right column. Their mixed
differences, in that order, are
\[
 -v,\ -2u,\ a+v,\ \beta+\omega,\ u+v,\
 \gamma,\ v,\ \beta+\omega,\ \gamma+v,\ -u.
\]
Each is nonzero, including at $H=T/3$, where $\beta=0$.  The bags
\[
 \{4,5,6\},\quad\{1,4,5\},\quad\{2,5,6\},\quad
 \{3,4,6\},\quad\{0,4\}
\]
form a width-two decomposition when the first bag is joined to each of
the other four.  Each pair is covered, and the bags containing any vertex
are connected.

We now verify, throughout the entire parameter interval, that the response
is
\begin{equation}\label{wf:response}
 G=(a,\omega,\omega,a,\omega,a,v,\omega,
 \omega,\omega+u,\omega+u,\omega,\omega+u,\omega,v,\omega).
\end{equation}
This finite minimization has only eight hidden states.  Its dependence on
$T,H$ can be checked without selecting sample parameters.  Put
\begin{equation}\label{wf:parameter-cone}
 \begin{gathered}
 s=\frac{T-H}{8}>0,\qquad \beta\ge0,\\
 a=\beta+4s,\quad u=2\beta+4s,\quad v=5\beta+8s,\\
 \omega=3\beta+8s,\qquad\gamma=4s.
 \end{gathered}
\end{equation}
Thus it is enough to express each complete-assignment energy minus its
claimed row response as a nonnegative combination of $\beta,s$.

Let $\mathcal H(x,z)$ be the sum of the ten cells at observed row $x$
and hidden row $z=(x_4,x_5,x_6)$.  For example, at $(x,z)=(0000,000)$,
the contributing cell forms are $a,\beta,u,\beta,\gamma$.  Hence
\[
 \mathcal H(0000,000)-G(0000)=2\beta+u+\gamma=4\beta+8s.
\]
At $(0000,001)$ the energy is exactly $a$, giving an attaining state for
the first row.  Table~\ref{wf:energy-table} supplies the same calculation
for all $128$ complete assignments: entry $(A,B)$ means
$\mathcal H(x,z)-G(x)=A\beta+Bs$.  Every coefficient is nonnegative, so
every hidden-state energy is at least the claimed response for all
parameters in \eqref{wf:domain}.  The zero entries provide attaining
states.  One fixed list, in observed-row order, is
\begin{equation}\label{wf:attaining-states}
 (001,000,000,000,001,010,100,000,
  001,000,000,000,001,010,100,100).
\end{equation}
This proves \eqref{wf:response} on the full interval.  Equivalently, if a
difference is written $(cT+eH)/8$, its two endpoint tests are
$3c+e\ge0$ and $c+e\ge0$, since
\[
 cT+eH=\frac{c+e}{2}(3H-T)+\frac{3c+e}{2}(T-H).
\]
The coefficient table is the finite certificate; no floating-point or
parameter-grid assertion enters the argument.

\begin{table}[!htbp]
\centering
\setlength{\tabcolsep}{3pt}
\small
\begin{tabular}{c*{8}{c}}
\toprule
 $x\backslash z$&000&001&010&011&100&101&110&111\\
\midrule
0000&(4,8)&(0,0)&(4,8)&(4,8)&(9,12)&(10,16)&(14,20)&(19,32)\\
0001&(0,0)&(3,4)&(0,0)&(7,12)&(5,8)&(13,24)&(10,16)&(22,40)\\
0010&(0,0)&(0,0)&(6,12)&(10,20)&(5,4)&(10,16)&(16,24)&(25,44)\\
0011&(0,0)&(7,12)&(6,12)&(17,32)&(5,8)&(17,32)&(16,28)&(32,60)\\
0100&(4,8)&(0,0)&(0,0)&(0,0)&(4,4)&(5,8)&(5,4)&(10,16)\\
0101&(4,8)&(7,12)&(0,0)&(7,12)&(4,8)&(12,24)&(5,8)&(17,32)\\
0110&(0,4)&(0,4)&(2,8)&(6,16)&(0,0)&(5,12)&(7,12)&(16,32)\\
0111&(0,0)&(7,12)&(2,4)&(13,24)&(0,0)&(12,24)&(7,12)&(23,44)\\
1000&(4,8)&(0,0)&(4,8)&(4,8)&(7,8)&(8,12)&(12,16)&(17,28)\\
1001&(0,0)&(3,4)&(0,0)&(7,12)&(3,4)&(11,20)&(8,12)&(20,36)\\
1010&(0,0)&(0,0)&(6,12)&(10,20)&(3,0)&(8,12)&(14,20)&(23,40)\\
1011&(0,0)&(7,12)&(6,12)&(17,32)&(3,4)&(15,28)&(14,24)&(30,56)\\
1100&(4,8)&(0,0)&(0,0)&(0,0)&(2,0)&(3,4)&(3,0)&(8,12)\\
1101&(4,8)&(7,12)&(0,0)&(7,12)&(2,4)&(10,20)&(3,4)&(15,28)\\
1110&(2,8)&(2,8)&(4,12)&(8,20)&(0,0)&(5,12)&(7,12)&(16,32)\\
1111&(2,4)&(9,16)&(4,8)&(15,28)&(0,0)&(12,24)&(7,12)&(23,44)\\
\bottomrule
\end{tabular}
\caption{Complete affine-energy certificate for \eqref{wf:ten-tables}.
Entry $(A,B)$ denotes $\mathcal H(x,z)-G(x)=A\beta+Bs$, with
$\beta\ge0$, $s>0$.  All $16\cdot8$ states are included; each observed
row contains a zero pair.}\label{wf:energy-table}
\end{table}

\begin{theorem}[Exact noncorner family]\label{wf:family}
Under the ternary import \ref{imp:ternary}, the target
\eqref{wf:target} has
\[
 d_{18}(F_{T,H})=a=\frac{3T-H}{8},\qquad
 \Delta(F_{T,H})=\frac{T-H}{2}.
\]
The nonnegative rational network \eqref{wf:ten-tables} attains the error
with ten genuine pairs and three hidden bits.
\end{theorem}

\begin{proof}
Clamp $x_0=0$ in any competing width-two presentation.  Its incident
factors become nonnegative unaries or a constant; the remaining graph is
a subgraph of the original graph with $x_0$ deleted.  Thus nonnegativity,
width at most two and the corresponding response slice are preserved.
Lemma~\ref{wf:slice} gives the lower bound $a$.

For the upper bound use \eqref{wf:response}.  At rows $0,3,5$ the error
is $a$, and at row $6$ it is $v-H=a$.  At rows $9,10,12$ the error is
$\omega-u=a$, as it is at row $15$.  All odd rows except $14$ have response
$\omega=T-a$.  The remaining discrepancy satisfies
\[
 |T-v|=\frac{|5T-7H|}{8}\le\frac{3T-H}{8}=a;
\]
the two inequalities inside this absolute value are precisely $H\ge T/3$
and $H\le T$.  Hence $\|F_{T,H}-G\|_\infty=a$.
\end{proof}

The ratio $a/\Delta=(3T-H)/(4(T-H))$ realizes every rational value $R\ge1$:
choose $H/T=(4R-3)/(4R-1)$.  This is an explicit family, rather than a
description of all targets in that range.  For comparison, its maximum
single-corner lower bound is $(3T-H)/12=2a/3$.  Indeed the only rows at
which the numerator $2F(p)-\sum_iF(p\xor e_i)$ can be positive are
\[
\begin{array}{c|cccc}
 p&1&2,4&7&11,13\\ \hline
 \text{numerator}&(3T-H)/2&3(T-H)/2&(7T-5H)/4&(3T-5H)/4.
\end{array}
\]
The first is largest on \eqref{wf:domain}; the comparison with row $7$
uses $3H\ge T$.  Its maximum raw three-input-majority bound is $T/4<a$.
The latter equality follows from
the three zero rows $0000,0011,0101$, whose majority is $0001$ of value
$T$; no raw majority bound can exceed $T/4$ because all entries lie in
$[0,T]$.  These comparisons do not exclude stronger nonnegative
combinations of the universal inequalities.

\begin{example}\label{wf:worked}
Under Import~\ref{imp:ternary}, for $T=10,H=9$ the gap is $1/2$ and the
optimal error is $21/8$. The
target and attaining response are
\begin{align*}
 F_{10,9}={}&(0,10,10,0,10,0,9,10,10,19/2,19/2,10,19/2,10,10,19/4),\\
 G={}&(21,59,59,21,59,21,93,59,59,97,97,59,97,59,93,59)/8.
\end{align*}
For its slice, a zero-target center would require
$30-3\eps\le9+5\eps$, and the target-nine center would require
$30-3\eps\le7\eps-9$.  They force errors $21/8$ and $39/10$,
respectively.  This illustrates the two capacity cases directly.
\end{example}

\subsection{Sharp resource necessity at the optimal radius}

\begin{theorem}[Ten pairs and three hidden variables are necessary]
\label{wf:resources}
Assume the strict ternary resource import \ref{imp:resource}.  Any finite
width-two presentation within uniform error at most $a$ of $F_{T,H}$
has at least ten genuine pairs and three nonisolated hidden variables.
This resource statement permits signed finite-real primitive cells.
Together with Theorem~\ref{wf:family}, the two resource bounds are
simultaneously attained at the optimal nonnegative approximation error.
\end{theorem}

\begin{proof}
Clamp $x_0=0$.  Every face margin of its response is at least
$2T-H-4a=(T-H)/2>0$.  The strict resource theorem
\cite[Theorem~13.1]{compression} therefore requires at least nine genuine
pairs and three nonisolated hidden variables in the clamped presentation.
Clamping preserves finiteness and width and does not create hidden
vertices; its costs need not be nonnegative for this import.

It remains to show that a genuine pair is lost at the clamped observation.
Aggregate repeated pair tables and absorb separable pairs into unaries
and a constant.  If $x_0$ were genuinely isolated, its response would have
the form $G(x_0,y)=R_0(y)+q_0(x_0)$.  The unary difference
$q=q_0(1)-q_0(0)$ would be independent of $y$.  At $y=000$ the error box
forces
\[
 q\ge F_{T,H}(1000)-F_{T,H}(0000)-2a=T-2a=u>0.
\]
At $y=111$ it instead forces
\[
 q\le F_{T,H}(1111)-F_{T,H}(0111)+2a=u-T+2a=0.
\]
This contradiction gives genuine degree $D\ge1$ at $x_0$.
If the original graph has $m$ genuine pairs, its clamped presentation
has exactly $m-D$: the incident pairs become unary, and all other
aggregated pair tables are unchanged.  Thus $m-D\ge9$ and $m\ge10$.
The three hidden vertices forced after clamping were already hidden and
nonisolated in the original presentation.  Finally
\eqref{wf:ten-tables} attains both counts.
\end{proof}

The signed-real extension concerns resource necessity within radius $a$.
It asserts no signed-cost optimal-error formula.  Nor does the theorem
claim an exact realization of the target, or resource necessity at a
larger allowed error.

\subsection{The entire universal cone is still insufficient}

Let $\mathcal C$ be the nonnegative cone defined by all $336$ nontrivial
cancelled four-row inequalities of Proposition~\ref{prop:exchange} and
its catalogue.  Every nonnegative pair-network response lies in this cone,
irrespective of its graph.  Nevertheless its projection distance need
not determine width-two fitting.

\begin{proposition}[A strict relaxation gap]\label{wf:cone-separation}
Let $F_0$ have value $10$ on every odd row, value $9$ on every even row
except $0,3,5$, and value zero on those three rows.  Then
\[
 \inf_{g\in\mathcal C}\|F_0-g\|_\infty=\frac52.
\]
Under the ternary import \ref{imp:ternary}, every nonnegative width-two
network has error at least $21/8$ from $F_0$, at any pair or hidden
budget.  In particular $d_{18}(F_0)\ge21/8>5/2$.
\end{proposition}

\begin{proof}
The majority inequality at rows $0,3,5$ is
$g(1)\le g(0)+g(3)+g(5)$.  Its violation by $F_0$ is $10$, and its
cancelled coefficient vector has $\ell_1$ norm four.  It therefore gives
the lower bound $5/2$ throughout $\mathcal C$.

For the matching cone upper bound, take the explicit point
\begin{equation}\label{wf:cone-point}
 g=\tfrac12(5,15,15,5,15,5,13,15,15,23,15,15,23,15,25,15).
\end{equation}
It is nonnegative and has error $5/2$.  Its membership in the cone is
an exact finite certificate: substitute $w=2g$ into each cancelled
catalogue normal and check that its signed dot product is nonpositive.
An equivalent direct check, avoiding reliance on a stored normal list,
is the following complete enumeration.  For each ordered tuple
$(x_1,x_2,x_3,x_4)\in\{0,\ldots,15\}^4$, apply the coordinate operation
of Proposition~\ref{prop:exchange} to obtain $y,z$, and check
\[
 w_y+w_z\le w_{x_1}+w_{x_2}+w_{x_3}+w_{x_4}.
\]
All $16^4=65{,}536$ comparisons hold for the displayed integer vector.
This checks every defining four-row inequality, including repeats and
cancelled or trivial cases.  The retained independent finite checker
reconstructs the coordinate operation and these integer comparisons;
it imports no projection solver.  This finite substitution together
with the displayed majority identity establishes the exact cone value.
Its scope is membership of this point in the specified finite cone;
it neither certifies a network realizing $g$ nor proves completeness
of the catalogue among all valid network inequalities.

For width-two networks, clamp $x_0=0$.  The target slice is exactly
$(0,10,10,0,10,0,9,10)$, so Lemma~\ref{wf:slice} at $T=10,H=9$ gives
the lower bound $21/8$.  Clamping preserves the required hypotheses,
as in the proof of Theorem~\ref{wf:family}.
\end{proof}

The separation target $F_0$ is distinct from $F_{10,9}$ in
Example~\ref{wf:worked}; their common clamped slice supports the same
lower argument, but their other even rows differ.  No full network
attaining $21/8$ for $F_0$ is asserted.  The strict gap proves that this
universal cone is insufficient for width-two fitting; it does not settle
whether the cone describes responses at unrestricted width.

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection{Scope and further directions}

The strict-regime procedure is complete only for errors strictly below half
the target's parity gap. Its other outcome excludes that open interval; it
does not return an attainer at the threshold. The seven-pair algorithm is a
sufficient exact recognizer, and an unsuccessful branch has no global
nonexistence meaning. The sharp family is a family, not a classification of
all targets. The signed-real resource obstruction is separate from the
nonnegative error optimum. The necessary inequality cone is not a network
representation theorem. Appendix~\ref{app:attainment} proves finite rational
attainment without claiming a practical general optimizer.

An eighteen-pair optimizer outside the covered regimes, smaller resource
frontiers, and approximation penalties for sources already known exactly
realizable remain further questions. The post-threshold examples here are
arbitrary fitting targets and need not have any exact pair-network realization.
The complementary graph-reduction and one-hidden equality classifications
retained in the support are not additional principal results of this paper.

\subsection{Research standard, status and verification}

This edition applies the \emph{AI Assisted Mathematical Research Public
Release Standard}, AIM-R v2.6 Accepted \cite{aimr}. The results are candidate
theorems supported by the written arguments, exact finite checks and scoped
AI reviews described in the accompanying Public Research Assurance Record.
They have not met the standard's established-status threshold. The dependence
on Propositions~\ref{imp:parity}--\ref{imp:resource} is explicit claim by
claim. Their published candidate proofs remain part of the trust structure;
new arithmetic checks do not independently prove them.

General implications are proved in the text. Finite checks confirm the
operation catalogue, literal energies, the displayed coefficient table,
capacity examples, certificate identities and selected program behavior.
The strict-regime lower checker reconstructs its linear inequalities and
branch coverage rather than accepting solver verdicts. The supporting
Verification and Reproducibility Report separates those roles from software
integrity and review. The exact-edition exposition assessment and component
reviews are separately recorded; AI assessment is prospective evidence about
readability, not evidence that a human mathematician understood the paper.
No proof-assistant formalization is claimed, and global historical priority
is unresolved.

\subsection{AI assistance and actual human assessment}

OpenAI GPT systems, used through Codex, contributed mathematical development,
proof checking and criticism, software, literature comparisons and exposition.
Anthropic Claude supplied an additional adversarial review of the first
edition and independent computational checks.
The support identifies the review contexts and the distinctions between
independent implementations and reuse of supplied code. Earlier companion
results retain their own AI-review and exposure records.

Robert Barritz directed the target, scope, checks and paper-preparation
decisions and retains publication and correction responsibility. No human
mathematician has examined this work. The author's project reading is
non-specialist reading; it is not independent mathematical verification.
No participating or external specialist review is implied by authorship,
AI agreement, an archive or a repository identifier.

\subsection{Tools and computational resources}

\paragraph{Tool and Computational Resource Disclosure.}
The supplied checkers and constructors use Python and exact integer or
rational arithmetic. Some strict-regime answers were produced by exact
linear programming; their rational lower certificates and literal networks
are checked separately. No numerical solver, accelerator, network service
or external AI system is needed to replay the advertised mathematical checks.
LaTeX produces the article. Local run settings, measured resource use and
software versions are in the subordinate report; AI-service inference
resources were not measured and are not estimated here.

\subsection{Reproducibility and supporting material}

This article and its companion archive are deposited together at
\href{https://doi.org/10.5281/zenodo.23642721}{doi:10.5281/zenodo.23642721}. The archive
\nolinkurl{RT_FOUR_BOUNDARY_APPROXIMATION_20261025_V3_SUPPORT.zip}, edition 3,
contains this article and its sources, a claim/dependency map, the Public
Research Assurance Record and Control Sheet, the accepted standard, exact
source packages and selected verification evidence. Begin with its
\nolinkurl{README.md} and \nolinkurl{REPRODUCE.md}; the subordinate report is
\nolinkurl{assurance/VERIFICATION_REPORT.md}. The quick route checks small
illustrative and certificate cases; the full route replays the declared
component checks. Neither route runs the enormous general host/witness bank
of Appendix~\ref{app:attainment}. A manifest establishes exact identities,
not mathematical correctness. The support records the exact reviewed and
prepared editions and the actual review limitations.

\subsection{Reuse and declarations}

Original article text, software and data are offered under CC0 1.0 Universal,
as identified in the accompanying license. Cited work and any separately
identified third-party material retain their applicable rights. No human
acknowledgement or statement of mathematical endorsement is implied. The
support assesses applicable declarations without inventing unknown funding
or interests from silence.

\subsection{Corrections}

Reports should identify the edition and affected statement and use the
author-approved public feedback form,
\href{https://tally.so/r/XxVr7O}{\nolinkurl{https://tally.so/r/XxVr7O}}.
Credible mathematical and load-bearing readability reports are handled under
AIM-R's correction process. Released editions are preserved, and substantive
corrections are linked to the affected edition.

\appendix\section{Rational attainment for an arbitrary target}\label{app:attainment}

The complete strict-regime procedure and the sufficient constructions in the
main text should not be confused with a practical algorithm for every input.
There is nevertheless a finite exact formulation of the general problem.
We give its proof to settle attainment and the real-versus-rational convention.

\begin{theorem}\label{thm:rational-attainment}
For every nonnegative rational $F:\B^4\to\Q$, the distance $d_{18}(F)$
is attained by a nonnegative rational presentation with at most eleven hidden
vertices. It is also the attained optimum among finite-real nonnegative
presentations. A finite rational linear-programming formulation supplies an
attainer and a matching family of dual lower identities in principle.
No polynomial bound on that formulation or practical complete optimizer is
asserted.
\end{theorem}

\begin{proof}
\emph{Reduce the number of hidden vertices.}
First aggregate repeated pair tables and absorb separable ones. A connected
component meeting no observed vertex contributes its nonnegative minimum as a
constant. A component meeting one observed vertex contributes a nonnegative
unary. One meeting two observed vertices contributes a nonnegative pair table
between them and uses at most one genuine pair. If that response is genuine,
the old connected component had at least one edge. This replacement cannot
increase the pair budget. It preserves width: contract a path between the
two observed vertices and delete the other vertices, leaving at most an edge.

Next eliminate a hidden vertex of degree at most two. At degrees zero and
one its minimum contributes respectively a constant or unary. At degree two
its minimized local energy contributes one nonnegative pair table on its two
neighbors, replacing two genuine edges by at most one. The resulting graph
is a minor of the old graph, so width at most two is preserved. Absorb newly
separable tables, repeat component replacement if components split, and
continue. Every step reduces the number of hidden vertices or genuine edges.

If hidden vertices remain, each has degree at least three. Every component
containing them meets at least three observed vertices, so at least three
observed vertices have positive degree. Writing $h$ for the remaining hidden
count and $m\le18$ for the pair count, the degree sum gives
$3h+3\le2m\le36$, hence $h\le11$. If no hidden vertex remains, the bound
is immediate. This reduction applies equally to nonnegative real cells.

\emph{Bound the primitive cells on a retained host.}
Let $a=\min F$, $b=\max F$, $E=(b-a)/2$ and $M=b+E$. The constant
$(a+b)/2$ is admissible, so it suffices to consider responses within error
$E$. Every such response is at most $M$. On the reduced host, replace each
primitive cell exceeding $M$ by $M$. A changed complete configuration then
has energy at least $M$, since all its other terms are nonnegative. A
minimizing configuration of old energy at most $M$ contains no cell exceeding
$M$ and survives unchanged. Thus the response is preserved. The nonnegative
constant was already at most $M$. Clipping may remove a genuine edge but
cannot create one outside the retained width-two host.

Pad with isolated zero-cost hidden vertices to have eleven of them. There
are finitely many simple labelled width-two hosts on these fifteen vertices
with at most eighteen edges. For each host choose a hidden state $z_x$ for
each of the sixteen observed rows. These states are upper witnesses, not
assumed unique optimizers. If $L_H(x,z)$ denotes the affine energy on host
$H$, impose
\begin{align}
 0\le\eps\le E,&\qquad 0\le\text{every primitive cell and constant}\le M,
 \label{eq:host-bounds}\\
 L_H(x,z)&\ge F(x)-\eps\quad\text{for every }x,z,\label{eq:host-lower}\\
 L_H(x,z_x)&\le F(x)+\eps\quad\text{for every }x.\label{eq:host-upper}
\end{align}
The lower inequalities constrain every hidden state, while the selected
states give the necessary upper bounds. Their finite union over hosts and
witness choices is therefore exact. Every branch is nonempty: set the
constant to $(a+b)/2$, every other primitive cell to zero, and $\eps=E$.

Each branch is a compact rational polytope. A linear minimum over it is
attained at a rational vertex: take a nonsingular active subsystem and solve
it over $\Q$. Minimize $\eps$ in every branch and take the least answer.
This yields a rational attainer for the global finite-real problem, proving
both assertions about the optimum. These are standard rational-polyhedral
facts; see \cite[Chapters~7--10]{schrijver}.

For completeness, write a branch as $Ay\ge r$ with objective $c^Ty=\eps$.
Rational linear-programming duality gives nonnegative rational multipliers
$\lambda$ with $A^T\lambda=c$ and $\lambda^Tr=\delta$ at its optimum.
They prove $\eps\ge\delta$ by direct multiplication. A lower certificate for
the overall optimum must cover \emph{every} host and witness branch; an
attaining branch alone is insufficient. Together with the literal attainer,
that finite family is a matching exact certificate.
\end{proof}

There can be $2^{11\cdot16}=2^{176}$ witness choices per host before any
compression. The argument proves finiteness and rational attainment, not
that this bank has been run. A certificate checker for a full implementation
would need to reconstruct and verify its entire coverage. The current
software does not advertise such a general optimizer. This appendix also
makes no input-grid-preservation claim: rational vertices can introduce new
denominators.

\end{document}